\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\der}{\mathrm{der}}

\newcommand{\scov}{\mathrm{sc}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Kp}{K^+}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\papername}{Independence of \texorpdfstring{\(\ell\)}{ell} for disconnected monodromy groups and recovery of constituents}
\hypersetup{pdftitle={\papername},pdfauthor={Christopher D. Long}}
\title{\papername}
\author{Christopher D. Long}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Assuming the companion and arithmetic twist assertions of constantterm/gln, we prove independence of the full algebraic monodromy group with its faithful representation after a finite extension of coefficients. We treat semisimple compatible systems over number fields with one de Rham member, allowing arbitrary component groups and actions on the center. One coefficient extension works for the irreducible constituents of all mixed tensor constructions after all finite base changes. We enlarge a member to make its connected derived group simply connected. Three auxiliary imaginary quadratic fields give subgroups on which the character lattice of the torus quotient is a permutation lattice. We glue comparisons over these subgroups using the center of the simply connected group and descend the result to the original representation.
\end{abstract}

\section{Statement}\label{statement}

Let \(K,E\) be number fields. Fix algebraic closures and put \(G_D=\Gal(\overline K/D)\) for finite \(D/K\) in \(\overline K\). For each finite place \(\lambda\mid\ell\) of \(E\) let
\[
 V_\lambda:G_K\longrightarrow\GL_n(\overline E_\lambda)
\]
be continuous and semisimple, defined over a finite local extension. Outside a fixed finite set of places of \(K\), assume unramifiedness at \(v\nmid\ell\) and a common characteristic polynomial in \(E[X]\) of geometric Frobenius there. Assume one member is de Rham at all places above its residue characteristic. The arithmetic input GLN is specified in Section~\ref{input}.

\begin{theorem}\label{main}
Assume GLN. There are a finite extension \(L/E\), an algebraic group \(G/L\) with split connected reductive identity component and constant component group \(\Gamma\), and a faithful representation \(r:G\hookrightarrow\GL_{n,L}\) with the following properties.
\begin{enumerate}
\item At every finite \(w\mid\lambda\) of \(L\) there is a Zariski dense continuous homomorphism \(s_w:G_K\to G(L_w)\) with \(rs_w\simeq V_\lambda\) over \(\overline E_\lambda\). Their projections to \(\Gamma\) are a single quotient \(G_K\twoheadrightarrow\Gamma\).
\item For every finite \(D/K\), put \(U=\operatorname{im}(G_D\to\Gamma)\) and let \(G_U\) be its inverse image. Every geometric irreducible algebraic representation of \(G_U\) has an \(L\)-model. For every such model \(R\), the \(Rs_w|_{G_D}\) form an absolutely irreducible compatible system over \(L\). Its good places include all places above the original good places, away from the coefficient characteristic.
\item For any mixed tensor construction \(B\) (including direct sums and duals), the constituents of \(B(V_\lambda)|_{G_D}\) are recovered with multiplicity by decomposing \(B(r)|_{G_U}\). These comparisons respect restriction, induction for finite extensions on the Galois side, conjugation and exterior powers. In particular absolute irreducibility and irreducibility on all open subgroups are independent of \(\lambda\).
\end{enumerate}
\end{theorem}

Here geometric irreducibility of an algebraic module means irreducibility over the algebraic closure. The coefficient embeddings at \(w\) are understood in the local identifications. For induction between subgroups of the component group we use the fields fixed by those subgroups. For general finite extensions the induction assertion concerns the companion comparison, since an induced representation can require a larger finite quotient.

For earlier results on neutral components using Lie-irreducible decompositions see Amadio Guidi \cite[\S4]{ag}. Part 3 answers the irreducibility question of Duan, Wang and Weiss \cite[Question 1.1]{dww} for weakly compatible systems. This part follows quickly from GLN. The group assertion requires comparing extension classes. Kazhdan, Larsen and Varshavsky \cite{klv} reconstruct the connected group. Drinfeld \cite{dr} reconstructs certain pro-semisimple groups from diagrams of representation semirings. We use his adjoint reconstruction. For the centers of simply connected groups we give a direct proof of the required special case of his coarse extension method. B\"ockle and Hui \cite{bh} supply simultaneous local splitting and the potentially abelian comparison. The lifting step follows the method of Patrikis \cite{pat2}. The new argument proposed here combines these inputs by varying the component quotient before descending to \(G\).

The extension \(L/E\) matters. Even a connected system from summands of products of Jacobians can fail to admit a common rational pair \cite{long}. Descent of the abstract group to \(E\) and residual irreducibility are separate questions.

\section{The companion comparison}\label{input}

Our arithmetic input GLN is a hypothesis. We use the following projection at revision \texttt{2e2c0bf} of \cite{gln}.
\begin{center}
\texttt{Results.arithmetic\_representations\_de\_rham.2.1}
\end{center}
This selects the \texttt{FontaineMazur} assertion in the weight-monodromy clause of \texttt{Results/Main.lean}, lines 198--201. The line numbers below refer to \texttt{Challenge.lean} at that revision. We need just the implications from the first entry of the equivalence list to the fourth and sixth entries (lines 25646--25658). We give the translation to classical terminology to specify the hypothesis independently of the formalization.

\paragraph{Domain.}
Realize each number field in \(\overline\Q\) and identify its algebraic closure with \(\overline\Q\) over that field (lines 1002--1008 and 25647). A geometric representation is continuous, unramified outside finitely many places and de Rham at every place above the coefficient prime. The inertia condition and the invariant subspace definitions of semisimplicity and irreducibility are in lines 19484--19495. In particular every irreducible has positive dimension. A continuous representation of a profinite group over \(\overline\Q_\ell\) has a finite local field of definition. The countably many finite extensions give closed preimage subgroups covering the domain. One is open by Baire, and one adjoins entries for finitely many coset representatives.

The de Rham test (lines 2775--2781) requires invariant periods to span after tensoring over \(\Q_\ell\), for every embedding into \(\overline\Q_\ell\). This is the usual test on restriction of scalars from a finite coefficient field. Indeed, choosing a basis of \(\overline\Q_\ell\) over that field gives a direct sum of copies with the same matrix action, and the span condition passes both to summands and to direct sums. The compatible local and global automorphisms in the test give the decomposition group action. The period ring uses the tilt modulo \(\ell\), Witt vectors, inversion of \(\ell\), completion at the Fontaine kernel and passage to fractions (lines 2671--2688). Completing the algebraic integers locally before forming the tilt gives the same quotients modulo \(\ell^a\). The lift in lines 2728--2740 is the usual action, determined on Witt vectors and hence on the localization and completion since it preserves the first filtration ideal and therefore its powers.

\paragraph{Companions.}
For every comparison \(\iota:\overline\Q_\ell\simeq\C\), each semisimple geometric member belongs to one system supplying semisimple geometric members for every coefficient prime and every comparison, including other comparisons at \(\ell\). Lines 22505--22539 give a finite coefficient field over \(\Q\), a finite exceptional set, polynomials and labeled weights. The \texttt{away} condition says that away from the coefficient characteristic a place is outside that set exactly when inertia acts trivially. At such a place the polynomial is that of the inverse of a lift of residue Frobenius, hence geometric Frobenius. This gives agreement at every common unramified place away from both characteristics without using the ramified Weil--Deligne assertions.

For \(e:\overline\Q\to\overline\Q_\ell\), the label is \(\iota e|_F\) over the base field \(F\). The condition \texttt{HasWeights} (lines 8448--8452) diagonalizes the semilinear action on a \(\C_\ell\)-basis on an open subgroup, with factors \(\chi_\ell^{-a_j}\) for the cyclotomic character \(\chi_\ell\). Thus the weights are the \(a_j\), with cyclotomic weight \(-1\). Restriction to a finite local extension leaves them unchanged, by the uniqueness of the decomposition into Tate twists over \(\C_\ell\). In particular duality negates the multiset.

\paragraph{Purity outside a finite set.}
For an irreducible geometric \(\rho\), the sixth entry factors the characteristic polynomial at every group element into those of irreducible representations. Brauer--Nesbitt identifies their direct sum with \(\rho\), so there is exactly one summand. Its \texttt{HasArithmeticTwist} witness (lines 25615--25624) gives \(m,u\geq0\), \(w\in\Z\), \(u=w+2m\), with \(\chi_\ell^{-m}\rho\) arithmetic of weight \(u\) by lines 21827--21828. At every place outside a finite set, away from \(\ell\), write \(q_v=Nv\). Geometric Frobenius has cyclotomic value \(q_v^{-1}\). Thus for every original eigenvalue \(\alpha\) and every comparison,
\[
 |q_v^m\iota(\alpha)|=q_v^{u/2},
 \qquad |\iota(\alpha)|^2=q_v^w .
\]
Indeed the arithmetic polynomial has coefficients in a number field and the bound holds for all embeddings of that field. A trivial determinant forces \(w=0\). The separate predicate \texttt{IsPure} (lines 22315--22318) requires only infinitely many places. That weaker quantifier would not justify the companion identification in Lemma~\ref{sc}.

We compare only algebraic data through the field isomorphisms. Unless varying a comparison explicitly, choose them to agree on \(E\). The companions of our distinguished member are the prescribed members by Chebotarev and Brauer--Nesbitt. In particular all are geometric.

\begin{lemma}\label{diagram}
For any single semisimple geometric representation \(W\) and its companions, the component quotient of \(G_K\) is common. Write \(\Delta\) for the quotient, \(F\) for its field and \(J_i\) for two monodromy groups over \(\C\). For every \(U\leq\Delta\) the companions identify
\[
 \Kp(J_{1,U})\simeq\Kp(J_{2,U})
\]
as semirings of algebraic representations, respecting the faithful classes, exterior powers, restriction, conjugation, induction and the representations inflated from \(U\). Adjoining any finite quotient \(\Delta'\twoheadrightarrow\Delta\) of \(G_K\) replaces \(J_i\) by \(J_i\times_\Delta\Delta'\), with compatible inflation maps.
\end{lemma}
\begin{proof}
Taking companions back is inverse by Chebotarev and Brauer--Nesbitt. Direct sums correspond, so indecomposable classes, here precisely the irreducibles, correspond with their multiplicities. The companion bijection respects tensor operations by the corresponding operations on Frobenius multisets and uniqueness. The closure on a direct sum of semisimple modules has reductive identity component, so these operations preserve semisimplicity. Restriction to a finite extension preserves semisimplicity and geometricity and takes powers of Frobenius. Conjugation transports places. Induction preserves geometricity by restriction to a normal core and finite descent for de Rham representations. It preserves semisimplicity by averaging a splitting from the core. Frobenius reciprocity then gives compatibility with induction.

Every irreducible algebraic representation of a group with reductive identity component in characteristic zero occurs in mixed tensors of a faithful module. Its matrix coordinates and inverse determinant generate the coordinate ring, and complete reducibility gives the assertion. Zariski density detects the constituents and their multiplicities. Finite-image objects in this category factor through the component group, and they are compared by their ordinary characters. Applying this to the regular representation of either component group gives both inclusions of the kernels. The closure on \(G_{F^U}\) is \(J_{i,U}\). For the last assertion adjoin the regular representation of \(\Delta'\). The kernel of the new finite quotient remains dense in \(J_i^\circ\) by finite index in \(G_F\), and all components are met.
\end{proof}

By \cite[Theorem 1.2]{klv} identify the connected groups with one pinned \(H\) so that the connected comparison is the identity. Here uniqueness up to inner conjugation identifies the \(\Delta\)-actions on the based root datum. Write
\[
 S=H^{\der},\quad M=Z(S),\quad Z=Z(H),\quad A=H/S,\quad B_i=J_i/S.
\]
We have \(1\to M\to Z\to A\to1\). The adjoint quotients \(J_i/Z=H_{\ad}\rtimes\Delta\) have the same comparison in these pinned coordinates. Indeed the diagrams trivial on \(Z\) are recognized by restriction to \(H\), and \cite[Proposition 4.7.1]{dr} gives an inducing isomorphism. The diagram required in \cite[\S4.3]{dr} uses restriction and conjugation, exterior powers and the map from finite quotient representations, all supplied by Lemma~\ref{diagram}. After normalization on \(H_{\ad}\) the inducing map fixes the unique pinned lifts of every component.

\begin{lemma}\label{abelian}
There is an identification \(B_1=B_2=B\) over \(\Delta\), inducing the comparisons on all subgroup preimages and the identity on \(A\). It can be chosen through a fixed number field model of \(B\) at every local place after a finite coefficient extension.
\end{lemma}
\begin{proof}
Take a faithful module of \(B_1\). Its Galois representation is geometric and potentially abelian, hence potentially locally algebraic by the character theorem of Serre (see \cite[\S4]{bh}). By \cite[Theorems 5.1, 5.2 and Proposition 5.6]{bh} it is obtained from a representation of the CM motivic group over a number field, composed with the local sections. Use the image of this algebraic representation as model. The sections are dense and their realizations are compatible, so uniqueness gives the claimed local groups. To check the maps to \(\Delta\), include its regular representation and use the same sections on the Artin quotient. Equivalently the maps agree by density on the distinguished side and the projection of each section to the absolute Galois group is the identity.

For \(F^U\), the CM group is the inverse image of \(G_{F^U}\) under the Artin projection. Its image is the preimage of \(U\) by density. Every algebraic irreducible of that image descends to some number field, by decomposing mixed tensors over \(\overline\Q\). Applying the same compatibility theorem there proves agreement on every label. The induced map on \(A\) is the identity since it is so on characters. For local matrix realizations use that two representations over an infinite field isomorphic after extension are isomorphic over that field. The intertwiner space is linear and the determinant is nonzero somewhere. This applies to a faithful quotient module realized locally, or to its image as an algebraic quotient.
\end{proof}

\section{A geometric enlargement}\label{enlarge}

We work first at the distinguished prime \(p\). Auxiliary representations will be compared by Lemma~\ref{diagram}. They need only be constructed at this prime.

\begin{lemma}\label{sc}
One may adjoin finitely many geometric representations of \(G_K\) so that the connected derived group of the joint closure is simply connected and maps by a central isogeny to the original connected derived group.
\end{lemma}
\begin{proof}
Pass temporarily to a finite Galois field \(D/\Q\) containing \(K\), the connectedness field and an imaginary quadratic field. Let \(P\) be the original connected adjoint group and \(P^{\scov}\to P\) its simply connected cover with kernel \(C\). The projection \(G_D\to P\) is dense. For each embedding \(\tau:D\to\overline\Q_p\) let \([\mu_\tau]\) denote the labeled Hodge--Tate cocharacter class in \(P\). For a chosen local embedding, the Hodge--Tate decompositions give a grading after extension to the completed algebraic closure. They are functorial and compatible with tensor products and duals. Every \(P\)-module is Hodge--Tate here by mixed tensor generation on the original connected group. The grading is therefore a cocharacter of the tensor automorphism group \(P\) over that completion. Its class is represented in the cocharacter lattice of a split maximal torus modulo the Weyl group, so no completed coefficients are needed for the class. Choices of extensions of a label give conjugate classes. We claim
\begin{equation}\label{sym}
 [\mu_{c\tau}]=[-\mu_\tau]
\end{equation}
for every complex conjugation \(c\) on the algebraic numbers in \(\overline\Q_p\).

Indeed take any irreducible algebraic \(P\)-module. Its pullback is irreducible by density, geometric by tensor generation, and pure of weight zero by its determinant. For a comparison \(\iota:\overline\Q_p\simeq\C\), set \(c=\iota^{-1}\operatorname{conj}\iota\) and \(\iota'=\iota c\). With comparison \(\iota'\), the dual has the original compared Frobenius polynomials cofinitely often, since \(\overline{\iota(\alpha)}=\iota(\alpha)^{-1}\) for each eigenvalue there. Thus the companion for \(\iota'\) at the same prime is the dual. Compare the weights at the single complex label \(\iota\tau=\iota' c\tau\). For the original module the multisets at \(\tau\) and \(c\tau\) must be negatives of one another. Every prescribed complex conjugation on the algebraic numbers arises this way by extending a comparison on the algebraic numbers using transcendence bases. We use no continuity of \(c\) on the coefficient field. Characters of all irreducibles separate semisimple classes. Evaluating at an element of infinite order gives conjugate elements. After conjugating into one maximal torus, a Weyl element identifies their values and hence the cocharacters by density of the powers. This proves \eqref{sym}.

Products of two complex conjugations thus preserve the classes. In the finite Galois group of \(D/\Q\), quotienting by the subgroup generated by all such products makes complex conjugation central of order two. It remains nontrivial by the imaginary quadratic subfield. The fixed field of that subgroup is CM, denoted \(D_0\). The classes factor through embeddings of \(D_0\) and occur in opposite pairs.

Embed \(C\) into a split torus \(T_0\) by a map \(j\). Set
\[
 \widetilde P=(P^{\scov}\times T_0)/\{(z,j(z)^{-1}):z\in C\},
 \qquad T_1=T_0/j(C).
\]
Then \(\widetilde P\to P\) has connected central kernel \(T_0\) and
\(\widetilde P\to P\times T_1\) is a central isogeny. Choose cocharacter lifts to \(\widetilde P\) on one embedding from each pair of \(D_0\) and take negatives on the partners. Lifts exist by surjectivity on cocharacter lattices for the torus kernel. Their projections to \(T_1\) are the labeled weights of a geometric character with values in \(T_1\), by the algebraic Hecke character construction \cite[Lemma 3.4]{pat2}, pulled back to \(D\).

Pair this character with the original \(P\)-map. At each label the pair of cocharacters lifts through the isogeny. Indeed we chose a lift for a representative of the first class with exactly the required second projection. Conjugation to another representative lifts over the algebraic closure and does not change the second projection.

Choose a finite local coefficient field \(E_p'\) over which all groups are split and the maps and representations are defined. The isogeny is an analytic isomorphism on sufficiently small open subgroups of local points. Restrict to the inverse image of the target subgroup, which amounts to a finite field extension, and use the inverse there. This continuous lift is unramified wherever the restricted pair is unramified, since the inverse sends the identity to the identity.

For the de Rham test, restrict scalars from \(E_p'\) to \(\Q_p\). At each place above \(p\), choose an embedding of the new base field inducing the place. In the factor for a coefficient embedding \(\sigma:E_p'\to\overline\Q_p\), the cocharacter is the \(\sigma\)-transport of the class labeled by the base embedding composed on the left with an extension of \(\sigma^{-1}\), restricted to \(D\). This follows by decomposing the tensor product with the coefficient field into its embedding factors. The same transport applies to the isogeny. Restriction to a finite extension repeats the old labels. Thus the cocharacter lifts in every factor. Reversing the grading convention inverts both cocharacters and leaves liftability unchanged.

For precision, Wintenberger's criterion \cite[Theorem 6.2(1)]{conrad} applies on inertia. The isogeny induces a Lie algebra isomorphism, the restricted pair is de Rham, and the continuous lift just constructed is therefore Hodge--Tate on inertia. Apply \cite[Proposition 6.5 and Corollary 6.7]{conrad} with the full local Galois group and the de Rham condition. The kernel is finite central of multiplicative type, and the additional continuous lifting hypothesis holds by construction. This gives a de Rham lift on the full local group. It differs from our lift by a character into the finite central kernel, so our lift is de Rham by finite descent.

Pass to a normal core over \(K\), take a faithful module of the lift and induce to \(K\). Over the core the resulting conjugates project to the original adjoint map up to its component automorphisms. The connected joint closure therefore maps onto the old connected group with kernel contained in a product of central tori. Its unipotent radical is trivial, and its derived group maps by central isogeny onto the old derived group. Projection to the chosen lift maps that derived group onto \(P^{\scov}\), since it surjects onto \(P\) and \(\widetilde P^{\der}=P^{\scov}\). This central isogeny to a simply connected group is an isomorphism. In particular the induced auxiliary module is semisimple. Over the core the connected closure has trivial unipotent radical by the same projection argument, and the remaining quotient is finite.
\end{proof}

\begin{lemma}\label{signs}
A further enlargement gives a quotient \(q:\Delta\twoheadrightarrow V=\F_2^3\). Put \(d=(1,1,1)\) and \(N=\ker q\). Then \(N\) maps onto the preceding component group, hence onto the original one, and its action on \(M\) has the same image as that of \(\Delta\). For each \(U\leq\Delta\) with \(d\notin q(U)\),
\begin{equation}\label{perm}
 X^*(A)\ \text{is a permutation lattice for } U,\qquad
 M_U\longrightarrow Z_U\ \text{is injective}.
\end{equation}
Subscripts on abelian kernels denote coinvariants on algebraically closed points.
\end{lemma}
\begin{proof}
Choose a finite Galois extension \(D_1/\Q\) containing \(K\) and the preceding connectedness field. Take three imaginary quadratic fields independent over \(D_1\), for instance by adjoining square roots of negatives of distinct odd primes unramified in \(D_1\). Denote the compositum with \(D_1\) by \(D_2\), and its maximal CM subfield by \(D_3\). Adjoin the regular representation of \(\Gal(D_2/K)\). The three signs give \(q\). If \(\Delta_1\) is the preceding component group, the map
\[
 \Delta\longrightarrow\Gal(D_2/K)
 =\Gal(D_1/K)\times V\longrightarrow\Delta_1\times V
\]
is surjective, including after the additions below. Here the first map exists because the regular module is faithful and finite. The last map uses the inclusion of the preceding connectedness field in \(D_1\). In particular \(N\) surjects onto \(\Delta_1\).

Consider the lattice of integer functions on embeddings of \(D_3\) whose sums on conjugate pairs are constant across pairs. Fix one embedding from each pair. Take the indicator of this half and, for each chosen embedding, its indicator minus that of its partner. This is an integral basis, since the first vector has pair sum one and the others freely generate the kernel of the common-sum map. Realize these vectors by algebraic Hecke characters on \(D_3\) as in \cite[Lemma 3.4]{pat2}, pull them to \(D_2\) by norm and induce the associated \(p\)-adic characters to \(K\). On \(G_{D_2}\) the added modules are sums of characters. The new connected derived group still maps isomorphically to the preceding one, since the joint connected group is a subgroup of the old group times a torus. Its diagram action, and hence the action on \(M\), factors through the preceding component group.

We verify the integral lattice assertion. Each old character of the connected abelian quotient on \(G_{D_2}\) has weights factoring through \(D_3\) with constant pair sum. Indeed the argument for \eqref{sym} for a pure character of weight \(a\) gives the dual times the \(a\)-th power of the character taking geometric Frobenius to \(Nv\), since \(\bar\alpha=(Nv)^a/\alpha\). The pair sum is therefore constant, and products of conjugations fix the function. A character with zero weights has finite image by local algebraicity and class field theory. On a connected closure this makes the weight map injective.

Over a common connectedness field the new torus quotient embeds into the product of the old torus quotient and the added character tori. Indeed any element in the kernel before dividing by the new derived group has old projection in the old derived group and trivial added coordinates. There is a unique derived element with those coordinates, since the new derived group maps isomorphically onto the old one. Equality of all coordinates gives equality in the joint group. Dualizing the resulting closed immersion of tori gives an integral surjection on character lattices. After pulling weights to the common field, they lie in the displayed lattice from \(D_3\) and contain its basis. This identifies \(X^*(A)\) with that lattice, with action through \(\Gal(D_2/K)\). Indeed take a connectedness field Galois over \(K\) containing \(D_2\). Conjugation there transports labeled weights by precomposition on embeddings, and pullback from \(D_3\) is injective. The field \(D_3\) is stable under this action, being fixed by the subgroup generated by products of complex conjugations.

If \(d\notin q(U)\), no orbit of embeddings under \(U\) meets its complex conjugate. Indeed an element taking an embedding to its conjugate reverses all three imaginary quadratic signs. Choose an invariant half of the pairs. The common sum and the values on this half are free integral coordinates permuted by \(U\). Consequently \(H^1(U,X^*(A))=0\) by Shapiro. In the exact character sequence of \(1\to M\to Z\to A\to1\) this gives surjectivity onto \(X^*(M)^U\) from \(X^*(Z)^U\). For any diagonalizable kernel, quotienting its complex points by all \((u-1)\)-images is dual to taking invariant characters. The images and their finite product are closed algebraic subgroups, and quotients are surjective on complex points. This proves \eqref{perm}. The condition matters even for the squaring sequence with kernel \(\mu_2\) and inversion on both tori. The kernel survives in coinvariants while the middle torus has trivial coinvariants.
\end{proof}

\section{Comparison of the pinned extensions}\label{coarse}

Work over \(\C\) with the enlarged system and the identifications in Section~\ref{input}. Put
\[
 P_i=\{x\in J_i:\text{conjugation by }x\text{ preserves the pinning of }H\}.
\]
Each \(P_i\) is an extension of \(\Delta\) by \(Z\), mapping onto \(B\) with kernel \(M\). An isomorphism between the extensions fixing \(Z,\Delta\) induces one between the \(J_i\) fixing \(H\), since \(J_i=HP_i\), \(H\cap P_i=Z\) and the actions on \(H\) agree. Even an abstract such map is algebraic, being translation in the \(H\)-coordinates on each component.

\begin{lemma}\label{coarselemma}
The comparisons induce a map between the lifts in \(P_i\) modulo \(Z\)-conjugacy. On the fiber of \(\gamma\in\Delta\) this is an isomorphism of torsors for \(Z_{\langle\gamma\rangle}\). It respects conjugations, positive powers and, over each \(U\leq\Delta\), the multiplication law after passage to \(Z_U\). Its image in \(B\) is the identity modulo \(A\)-conjugacy.
\end{lemma}
\begin{proof}
Write \(C=\langle\gamma\rangle\). For a \(C\)-invariant dominant weight \(\nu\) of \(H\), the irreducible of highest weight \(\nu\) extends to \(J_{i,C}\). A pinned lift \(x\) acts by the pinned intertwiner normalized on a highest vector, times a scalar chosen so its \(|C|\)-th power acts as \(x^{|C|}\in Z\). The choices differ by characters of \(C\).

For lifts \(x\in P_1,y\in P_2\) over \(\gamma\), form the ratio of highest-line scalars at \(x,y\) for corresponding extensions. This is independent of the twist. It is multiplicative in \(\nu\), because the constituent of highest weight \(\nu+\nu'\) in a tensor product occurs once on \(H\) and its highest line is the product line. The ratio therefore defines a homomorphism on \(X^*(T)^C\), where \(T\) is the pinned torus. Indeed a large multiple of the sum of positive roots shifts any invariant weight to a dominant one. On the invariant root lattice \(Q^C\) the ratio is trivial by the adjoint comparison. As \(Q\) is a permutation lattice on simple roots, \(H^1(U,Q)=0\) for every \(U\), so
\[
 X^*(T)^C/Q^C=X^*(Z)^C.
\]
Thus there is a unique class in \(Z_C\) by which to multiply \(y\) to make all scalars agree. Translating both lifts by the same central element leaves the ratios unchanged. For conjugation by a component, use pinned representatives on both sides. They transport the highest line to the line for the transported weight, and Lemma~\ref{diagram} identifies the transported extensions. Changing a pinned representative only conjugates the new lift by \(Z\). This proves both equivariances. For weights coming from \(A\) one can use extensions inflated from \(B_C\), the preimage of \(C\) in \(B\). Lemma~\ref{abelian} identifies these extensions. Hence the two images differ by an element killed by all invariant characters of \(A\), exactly the subgroup \((\gamma-1)A\).

For matched lifts \(x,y\), corresponding characters on \(J_{i,C}\) agree at \(hx,hy\) for every \(h\in H\). For an irreducible with a single \(H\)-type, the type extends and its multiplicity space is an irreducible of the cyclic quotient, of dimension one. For more than one type the generator permutes the isotypic spaces without fixed points, giving trace zero.

For \(b\geq1\), induce a character from the preimage of \(C'=\langle\gamma^b\rangle\) to the preimage of \(C\) and apply the \(b\)-th Adams operation. At \(hx\) this gives \([C:C']\) times the original character at \((hx)^b\), since powers of \(hx\) represent the cosets and commute with that power. The same holds for \(hy\). The comparison preserves Adams operations by exterior powers. Take \(h\) along the sum of positive coroots, invariant under \(\Delta\), so that \((hx)^b=h^b x^b\). For a \(C'\)-invariant highest weight the highest exponent in the character of an extension comes only from the highest line, by strict dominance. For a torus the module has one weight. Thus the scalars at \(x^b,y^b\) agree, proving power compatibility.

For multiplication over \(U\), take \(\chi\in X^*(Z)^U\). Lift it to a \(U\)-invariant dominant weight by \(H^1(U,Q)=0\) and the same shift. Pushing the second pinned extension over \(U\) out by \(\chi\) gives a class in \(H^2(U,\C^\times)\) with trivial action. It comes from roots of unity since the quotient by torsion is uniquely divisible and has zero positive cohomology for a finite group. Here the roots of unity encode scalar multipliers with \emph{trivial} action, identified with the constant group \(\Q/\Z\). Tate's vanishing \(H^2(G_{F^U},\Q/\Z)=0\) for trivial discrete coefficients \cite[Theorem 2.1.1]{pat1} kills this class after inflation. By compactness a continuous trivializing cochain into this discrete group is constant on the cosets of an open normal subgroup of \(G_{F^U}\). Intersect it with \(G_F\) and take the core in \(G_K\). The resulting finite Galois extension \(F'/K\) gives a finite \(\Delta'\) as in Lemma~\ref{diagram} on whose preimage \(U'\) the obstruction vanishes.

Put \(\pi:\Delta'=\Gal(F'/K)\to\Delta\). Then \(U'=\pi^{-1}(U)\) fixes \(F^U\), with \((F')^{U'}=F^U\). The enlargement of the finite quotient only adds finite-image modules at this stage, so it leaves \(H\) and the pinning unchanged. On the pulled-back second pinned extension over \(U'\), \(\chi\) extends to a character. Indeed choose representatives \(r_a\) for \(a\in U'\). The vanishing gives scalars \(l_a\) with
\[
 l_a l_b/l_{ab}=\chi(r_a r_b r_{ab}^{-1}).
\]
Then \(z r_a\mapsto\chi(z)l_a\) is multiplicative by invariance of \(\chi\). It is algebraic on each component, being a constant times \(\chi\) in translated coordinates. Multiplying normalized pinned intertwiners by this character gives an extension of the chosen highest-weight module, since the intertwiners compose and the actions agree on \(Z\). Its companion restricts to the same irreducible on \(H\), hence also gives a character on the highest line over the first pinned extension.

Fix matched pairs \(x_u,y_u\) downstairs for \(u\in U\). For any lift \(u'\in U'\) the two highest-line characters have equal values at \((x_u,u')\) and \((y_u,u')\). Indeed, on the cyclic preimage of \(\langle u'\rangle\) an extension is an inflated cyclic extension from \(\langle u\rangle\) up to a character of \(\langle u'\rangle\). Indeed the pullback has the same irreducible \(H\)-restriction, so the ratio of the two actions on each coset is scalar by Schur's lemma, and these scalars form a character. Inflation here is restriction from \(G_{F^{\langle u\rangle}}\) to \(G_{(F')^{\langle u'\rangle}}\) on the Galois side. Lemma~\ref{diagram} preserves this restriction and the finite character. Thus the twist contributes the same scalar on both sides. Use \(u',v',u'v'\) as the three lifts. Multiplicativity now gives
\[
 \chi(x_u x_v x_{uv}^{-1})=\chi(y_u y_v y_{uv}^{-1}).
\]
Both arguments are in \(Z\). The refinement can depend on \(\chi\), since this equality is downstairs. All such \(\chi\) separate \(Z_U\), proving multiplicativity in the central pushouts.
\end{proof}

We prove the specific lifting statement we need, following the framework of \cite[Appendix C]{dr}. A coarse section of an extension by an abelian module assigns a lift modulo conjugation by the module to each element, compatibly with conjugation and powers, giving a homomorphic section after passage to subgroup coinvariants over each subgroup.

\begin{lemma}\label{induced}
Let a finite group \(U\) act by pinned automorphisms on a simply connected semisimple group \(S\). A coarse section of an extension of \(U\) by \(M=Z(S)\) lifts to a splitting, unique up to \(M\)-conjugation.
\end{lemma}
\begin{proof}
First consider a single simple factor, its stabilizer \(U_0\) and its center \(M_0\). Write \(E_0\) for an extension with the given coarse section and \(K_0\) for the kernel of the action on \(M_0\). Over \(K_0\) the coarse section is an actual splitting \(s_0\), since the coinvariant quotient changes nothing. Its image is normal in \(E_0\) by conjugation compatibility. Divide by \(s_0(K_0)\), obtaining an extension by \(M_0\) of the action image \(Q_0=U_0/K_0\).

The prescribed classes descend to this quotient. Indeed, for \(g\in U_0\), \(k\in K_0\), multiplication on \(\langle g,k\rangle\) identifies the lift of \(gk\) with that of \(g\) times \(s_0(k)\) modulo \((g-1)M_0\), exactly the conjugacy ambiguity over \(g\). Moreover \(E_0\) is the pullback of the quotient extension along \(U_0\to Q_0\). The natural map is injective and the orders agree. Thus a splitting realizing the descended classes lifts with the prescribed values, and every realizing splitting factors this way.

By the classification of Dynkin diagrams \(Q_0\) is cyclic or is \(S_3\) acting by triality on \(M_0=\F_2^2\) in type \(D_4\). In the cyclic case choose any representative of the class over a generator. Its order is correct by power compatibility at the identity. Its powers realize every class and the choice is unique up to conjugation by \(M_0\). In the triality case the normal subgroup of order three has zero invariants and vanishing positive cohomology on \(M_0\), the latter by averaging. The extension spectral sequence gives \(H^1(Q_0,M_0)=H^2(Q_0,M_0)=0\). Hence a splitting exists and is unique up to conjugation. It realizes the classes since for every nonidentity \(g\) the kernel of the norm for its order is \((g-1)M_0\). For order three \(g-1\) is invertible, and for order two \(1+g=g-1\) has rank one and square zero. The difference from a prescribed lift lies in that kernel by power compatibility. This proves directly the case of \cite[Proposition C.2.3(a)]{dr} needed here.

For an orbit of factors the module is coinduced from such a center \(M_0\) over a stabilizer \(U_0\). Restrict the extension to \(U_0\) and push out by projection to the identity coset. The coarse conditions pass to this quotient by functoriality of subgroup coinvariants. The resulting coarse section lifts by the preceding case. Shapiro in degree two gives a splitting of the original extension. Shapiro in degree one allows its restriction and projection to match the specified splitting up to \(M_0\)-conjugation and gives uniqueness if it realizes the whole section.

Subtract this splitting. The remaining value at \(g\) is in \(M_{\langle g\rangle}\). For each \(g\)-cycle on \(U/U_0\), of length \(b\) with representative \(tU_0\), the coinvariant of its summands identifies with the coinvariant of the fiber there under \(g^b\). Project to this fiber after applying \(1+g+\cdots+g^{b-1}\) in additive notation. The map kills \((g-1)\)-relations modulo \(g^b-1\). Inclusion of that fiber gives the inverse, since every other summand may be transported into it and only the identity term of the sum returns the chosen fiber to itself. By powers and conjugation the projected value is the identity-coset value at \(t^{-1}g^bt\in U_0\), hence zero. This proves the assertion on the orbit. Products follow coordinatewise.
\end{proof}

\section{Gluing and return to the original system}\label{glue}

Form the group
\begin{equation}\label{delta}
 1\longrightarrow M\longrightarrow
 \mathcal D=(P_1\times_B P_2)/\operatorname{diag} Z
 \longrightarrow\Delta\longrightarrow1.
\end{equation}
The diagonal is normal because the two actions agree. The kernel identification sends a pair over the identity component to its second entry divided by its first. Splittings are exactly isomorphisms of the pinned extensions over \(B\) fixing \(Z\). For each first entry the splitting selects a unique second entry.

Call \(U\leq\Delta\) admissible if \(d\notin q(U)\), with \(q,d,N\) from Lemma~\ref{signs}. We check how to obtain a coarse section with the smaller kernel. Include \(\mathcal D\) in
\[
 \mathcal E=(P_1\times_\Delta P_2)/\operatorname{diag} Z .
\]
This induces \(M\hookrightarrow Z\) on kernels. In \(\mathcal E\) any matched pair over \(\gamma\) specifies a class modulo \((\gamma-1)Z\), independent of the first lift by the torsor property of Lemma~\ref{coarselemma}. The pair can be taken in \(\mathcal D\). Indeed its images in \(B\) are \(A\)-conjugate and the conjugator lifts to \(Z\), so conjugate the second entry accordingly.

For admissible \(U\) and \(\gamma\in U\), any two such choices in \(\mathcal D\) differ by an element of \(M\) dying in \(Z_{\langle\gamma\rangle}\). By \eqref{perm} they define the same class in the fiber modulo \(M\)-conjugacy. Power and conjugation compatibility follow by the same injection at the target element. For each \(U'\leq U\), the defect of multiplying two representatives versus the representative of the product lies in \(M\) and dies in \(Z_{U'}\) for elements of \(U'\), by the multiplication assertion of Lemma~\ref{coarselemma}. Now use \(M_{U'}\hookrightarrow Z_{U'}\). Thus these classes give a coarse section on every admissible subgroup, with identical restrictions on overlaps. Lemma~\ref{induced} gives a realizing splitting there, unique up to \(M\)-conjugation.

\begin{lemma}\label{patch}
There is a splitting of \eqref{delta} realizing the comparisons on all admissible subgroups, unique up to \(M\)-conjugation.
\end{lemma}
\begin{proof}
Let \(V_i\) be the plane where coordinate \(i\) vanishes and \(\Delta_i=q^{-1}(V_i)\). Fix a realizing splitting \(s\) over \(N\). By Lemma~\ref{induced} conjugate a realizing splitting on each \(\Delta_i\) by \(M\) so that it restricts to \(s\). On \(\Delta_i\cap\Delta_j\) the two restrictions realize the same coarse section. By that lemma they differ by conjugation by some \(m\in M\). Since they already agree on \(N\), we have \(m\in M^N=M^\Delta\). Such an \(m\) is central in \(\mathcal D\). Thus these restrictions agree pointwise. The same argument makes each normalized plane splitting unique.

Take arbitrary \(a_i\in\Delta\) over the three basis vectors. Their lifts \(\widetilde a_i\) are unambiguous by the intersections. Use the convention \([x,y]=xyx^{-1}y^{-1}\). The plane splittings give
\[
 \widetilde a_i^2=s(a_i^2),\qquad
 [\widetilde a_i,\widetilde a_j]=s([a_i,a_j]),\qquad
 \widetilde a_i s(n)\widetilde a_i^{-1}=s(a_i n a_i^{-1})\quad(n\in N).
\]
These are all relations needed in addition to multiplication in \(N\). Indeed every word reduces by them to \(n a_1^{b_1}a_2^{b_2}a_3^{b_3}\) with \(b_i\in\{0,1\}\), and projection to \(V\) followed by cancellation gives uniqueness in \(\Delta\). Thus the lifted words define a homomorphic section. No splitting of \(q\) is needed.

It agrees on the coordinate preimages because each is generated by \(N\) and the two corresponding basis lifts. Every element with sign different from \(d\) lies in at least one such preimage. Hence it realizes the prescribed classes elementwise even on admissible subgroups contained in none of the three preimages. Uniqueness follows from the normalized plane splittings and generation.
\end{proof}

For clarity, uniqueness here also applies to any isomorphism over \(B\) fixing \(H\) that realizes the label comparisons on admissible subgroups. Such a map gives a splitting of \eqref{delta}. Its pairs pass the highest-line tests on each admissible cyclic subgroup, so by \eqref{perm} it gives the prescribed coarse section there.

The corresponding isomorphism of \(J_1,J_2\) over \(B\) agrees with all characters on admissible components, by the cyclic test. We do not need to assert this on the remaining components of the enlarged group.

Let \(\Delta_0\) be the original component group, and \(p_i:J_i\to G_i\) the projections to the original monodromy groups. The action on the original summand is among the compared labels. Thus if \(x\in\ker p_1\) has component in \(N\), the corresponding element on the second side acts trivially on that summand. To justify this even for nonsemisimple \(x\), the kernel on the preimage of \(N\) is determined by the module there, and the two modules there are isomorphic by character equality. For a general component in \(\ker(\Delta\to\Delta_0)\) one must still check the kernel.

The map \(\ker p_i\to\ker(\Delta\to\Delta_0)\) is onto since \(H\) maps onto the original connected group. Indeed the image of the identity component under a surjection has finite index and is connected. The finite kernel \(\ker(\Delta\to\Delta_0)\) maps onto \(V\) by independence of the signs. It is therefore generated by its elements above \(0,e_1,e_2,e_3\). Lifting these generators inside \(\ker p_i\), together with the connected-component intersection, proves equality of the two kernels under the comparison, using the cyclic preimages of those generators. Hence the isomorphism descends to the original groups. Every original component has a lift in \(N\). For any \(U_0\leq\Delta_0\), inflate its modules to the preimage of \(U_0\) in \(N\); the corresponding algebraic group maps onto \(G_{i,U_0}\). The comparison there is the original one by restriction of Galois representations, with irreducibility preserved by surjectivity. Pullback along this surjection reflects isomorphisms. In particular the argument uses a single group isomorphism simultaneously for all original subgroup labels. This proves full comparison over algebraic closures.

\section{Simultaneous descent and constituent recovery}\label{local}

We supply details because an isomorphism over algebraic closures need not by itself give a single field of local models.

\begin{lemma}\label{labels}
For a fixed geometric member \(W\) and component group \(\Delta\), a single finite number field contains the good Frobenius coefficients for all irreducible labels on all subgroup preimages. This holds also after arbitrary finite base changes.
\end{lemma}
\begin{proof}
Fix the comparison at the distinguished prime. For each \(U\leq\Delta\) choose finitely many irreducible characters generating the complex algebra of regular class functions of \(J_U\). This algebra is finitely generated by reductive invariant theory and spanned by irreducible characters by algebraic Peter--Weyl. Every irreducible character is a rational linear combination of monomials in the chosen generators. Indeed any complex expression gives a finite consistent linear system over \(\Q\) by expanding the monomials in the basis of irreducibles with integral tensor multiplicities.

Apply GLN over \(F^U\) to each chosen generator separately. There are only finitely many generators and subgroups. Include their GLN coefficient fields and that of \(W\) in one finite extension \(L\). Use comparisons extending the given embedding of \(L\) into \(\C\). At a place over a good place of \(W\), all generators are unramified away from the coefficient characteristic because they occur in mixed tensors. Hence this place is good for their GLN systems, by the unramified equivalence in the member definition applied at a different coefficient characteristic. This works also for the entire prescribed good set when \(W\) is the original member.

For any other label apply its rational expression to traces of every positive power of Frobenius. The comparison preserves the expression by Lemma~\ref{diagram}. Traces of powers for generators are determined over \(L\) by their polynomials, so Newton identities give the polynomial of the label over \(L\), uniformly at every permitted coefficient place. This argument requires neither adjoining individual eigenvalues nor taking an infinite compositum.

For arbitrary \(D/K\) put \(U=\operatorname{im}(G_D\to\Delta)\). We have \(F^U=F\cap D\) and \(G_{DF}\) is dense in \(H\) under the given representation, by finite index in \(G_F\). Thus the closure on \(G_D\) is \(J_U\). The labels restrict irreducibly and good polynomials follow by residue-degree powers from \(F^U\).
\end{proof}

\begin{lemma}\label{forms}
For a fixed group with reductive identity component over \(\C\) and finite group of components, there is a number field model with split pinned identity component, constant components and models of all irreducibles on all subgroup preimages over the same field.
\end{lemma}
\begin{proof}
Use the split root datum and pinned action. Choose the pinned extension cocycle with values in torsion of the center, since the quotient by torsion is uniquely divisible and the component group finite. These finitely many values are defined over a number field. On the stabilizer of each highest weight the pinning intertwiners normalized on a highest vector are defined over the split field and compose. The only remaining multiplier on its multiplicity space is evaluation of the central cocycle by the central character, up to inversion. All such multipliers have values in one finite group of roots of unity. There are only finitely many resulting finite central extensions of subgroups. Take a simultaneous splitting field for their ordinary representations. The isotypic decomposition and induction from the stabilizer now realize all irreducibles. The stabilizer module is the tensor of the highest-weight module with the corresponding projective multiplicity module, and the translates are its distinct isotypic blocks.
\end{proof}

Apply these lemmas to the enlarged group at the distinguished place. Take the number field model \(J_*\) with its original summand, and write \(B_*=J_*/S\). We can arrange that the chosen identification from \(B_*\) to the CM model of Lemma~\ref{abelian} is defined over a number field. Indeed the isomorphism of split tori is integral on lattices. After fixing this map and the component map, the images of finitely many component representatives satisfy algebraic equations over \(\overline\Q\); existence over \(\C\) gives a solution over \(\overline\Q\). The discrepancy is a 1-cocycle of \(\Delta\) in \(A(\C)\). Modulo coboundaries it is represented by torsion, again by unique divisibility of the quotient by torsion. Correct by that algebraic cocycle. The remaining conjugation by \(A\) lifts to conjugation by \(Z\) on \(J_*\). Absorb it into the initial identification. This changes no label or pinning.

Choose \(L\) containing the preceding fields and those of Lemma~\ref{labels} for both the enlarged and original systems. Fix the embedding of \(L\) into \(\C\) using the distinguished comparison. At each finite \(w\) use a comparison extending this embedding. We explain the local data before descending the isomorphism.

Apply \cite[Theorem 1.3]{bh} to the enlarged system, the original summand and its complement, omitting any zero module. These are finitely many semisimple systems with number field coefficients by GLN. Take the compositum of the resulting coefficient extensions with \(L\), still denoted \(L\). Henceforth \(k=L_w\). Use the direct sum of the local models of the summands. It is isomorphic over \(k\) to the model of the enlarged system by the intertwiner argument in Lemma~\ref{abelian}, so its closure \(J_w\) has split neutral component. Its components are rational because all meet the local Galois image. The projection to the original local group is now defined over \(k\).

For the potentially abelian map, append the local realization of the faithful CM quotient module of Lemma~\ref{abelian}. Over \(\bar k\) its class corresponds to that quotient by compatibility. An intertwiner identifies its Galois map with the composite of the enlarged map and an algebraic quotient map. Consequently the joint closure is the graph of this quotient over \(\bar k\). Projection of the graph to \(J_w\) is an isomorphism already over \(k\) by faithfully flat descent. The other projection therefore identifies \(J_w/(J_w^\circ)^{\der}\) with the prescribed CM image over \(k\), compatibly with all the labels in Lemma~\ref{abelian}.

On each subgroup preimage every geometric irreducible class on \(J_w\) is invariant under \(\Gal(\bar k/k)\). Indeed evaluation on the dense image of \(G_{F^U}\) commutes with this Galois action since the image is \(k\)-rational. Its Frobenius polynomials lie in \(k\) by Lemma~\ref{labels}. Chebotarev and density therefore give the assertion. On the model side this invariance follows from Lemma~\ref{forms}.

Choose split pinnings over \(k\) on both neutral components. The comparison of based root data gives a pinned \(k\)-isomorphism. Its map on \(A\) is the prescribed one because the maps agree on all characters. Any inner adjustment needed to obtain this normalization can be made by an element of \(S(\bar k)\), since \(S(\bar k)\to H_{\ad}(\bar k)\) is onto. This preserves the prescribed map on all of \(B\). An arbitrary element of \(H\) could change it by conjugation in \(A\).

Use Lemma~\ref{patch} in these coordinates to get \(f:J_{*,\bar k}\to J_{w,\bar k}\) with those maps on \(H\) and \(B\). For each \(\sigma\in\Gal(\bar k/k)\), \({}^{\sigma}f\) has the same maps on \(H,B\) and realizes the same admissible comparisons by the preceding invariance. Thus \(c_\sigma=f^{-1}{}^{\sigma}f\) is conjugation by an element of \(M\), by the uniqueness in Lemma~\ref{patch}. This is a continuous cocycle, since the algebraic isomorphism uses only finitely many coefficients over \(k\).

Let \(T_S\) be the split maximal torus of \(S\) from the chosen pinning. It contains \(M=Z(S)\). Conjugation on \(J_*\) by \(T_S\) has kernel precisely \(M^\Delta\). Indeed centralizing \(S\) puts an element of \(T_S\) in \(M\), which already centralizes \(H\), and centralizing component lifts imposes the fixed-point condition. Hence we have Galois-equivariant inclusions
\[
 M/M^\Delta\ \hookrightarrow\ T_S/M^\Delta\ \hookrightarrow\ \Aut(J_*)
\]
on geometric points. The middle group is a split torus since its character group is a sublattice of the trivial Galois lattice \(X^*(T_S)\). Thus \(c\) is a cocycle in a split torus. Hilbert 90 gives an element \(b\) of that torus over \(\bar k\) with \(c_\sigma=b({}^{\sigma}b)^{-1}\). We obtain \({}^{\sigma}(fb)=f c_\sigma{}^{\sigma}b=fb\), so \(fb\) descends to \(k\).

Over \(\bar k\) this correction is conjugation by a point of \(T_S\). It may change the pinning, but it fixes \(B\) because \(T_S\subset S\). It preserves the component map, every subgroup label and the original kernel. We have used neither a rational lift of \(b\) nor vanishing of cohomology in a finite center.

The image of \(J_*\) on the original summand gives \(G/L\). Its identity component is a quotient of the split connected group by a normal subgroup, hence split by the image of a split maximal torus. Its component group is the corresponding constant quotient of \(\Delta\). Section~\ref{glue} identifies each local quotient with its base change. Transport the enlarged local Galois map back to \(J_*(L_w)\) and project to \(G(L_w)\) to obtain \(s_w\). This preserves the original component map and density. All irreducible modules of its subgroup preimages have \(L\)-models by inflation to \(J_*\) and descent through the quotient. For a given label the companion comparison on the original group holds by Section~\ref{glue}, so Lemma~\ref{labels} gives the polynomial assertion with the chosen \(L\)-structure. Density identifies every constituent and multiplicity. This proves Theorem~\ref{main}.

\begin{corollary}\label{projectors}
For each \(D,B\) in Theorem~\ref{main}, the whole algebra of equivariant endomorphisms of the tensor construction, with its primitive central idempotents, is obtained by scalar extension from one split semisimple \(L\)-algebra. Distinct summands indexed by those idempotents give distinct systems of irreducible Frobenius polynomials even if one discards any finite set of places of \(D\).
\end{corollary}
\begin{proof}
Write \(B(r)|_{G_U}=\bigoplus_R R\otimes L^{m_R}\) over \(L\), indexing by distinct absolute types of positive multiplicity. This decomposition exists by Theorem~\ref{main} and descent of the evaluation maps from the multiplicity spaces. The commutant is \(\prod_R\operatorname{Mat}_{m_R}(L)\) by absolute irreducibility. At every completion the same product after scalar extension is the Galois commutant by density. The primitive central idempotents project to the isotypic blocks, and a matrix unit on the diagonal in each factor recovers one copy. If two resulting irreducible polynomial families agree cofinitely, Chebotarev at one completion gives isomorphic modules. Density then identifies the two types.
\end{proof}

This recovery uses global labels. Factoring each polynomial separately can give spurious candidates. For example the permutation representation of \(A_4\) on four letters minus its constant line is irreducible over \(\C\). Its character takes values \(3,-1,0\) on the identity, double transpositions and three-cycles, so its squared norm is one. Every element has at least two cycles on four letters and hence still has eigenvalue one on this irreducible module. Thus a common linear factor at every element need not come from a common line.

\paragraph{Use of AI.}
OpenAI Codex was used to develop the argument, draft and revise the manuscript, search the literature, inspect the stated GLN dependencies and run local checks. The finite tests do not verify the general proof. We assume the specified GLN implications without rebuilding the Lean project.


\begin{thebibliography}{10}
\small\raggedright
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{ag} F. Amadio Guidi, \emph{Independence of algebraic monodromy groups in compatible systems}, \href{https://arxiv.org/abs/1905.05028}{arXiv:1905.05028}.
\bibitem{bh} G. B\"ockle and C.-Y. Hui, \emph{On coefficients, potentially abelian quotients, and residual irreducibility of compatible systems}, \href{https://arxiv.org/abs/2602.16452}{arXiv:2602.16452}.
\bibitem{conrad} B. Conrad, \href{https://math.stanford.edu/~conrad/papers/locchar.pdf}{\emph{Lifting global representations with local properties}}, \S6.
\bibitem{gln} constantterm, \emph{gln}, revision \texttt{2e2c0bf}, \href{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/Results/Main.lean\#L190-L202}{assembled results}, \href{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/Challenge.lean\#L25646-L25659}{statement}.
\bibitem{dr} V. Drinfeld, \emph{On the pro-semisimple completion of the fundamental group of a smooth variety over a finite field}, \href{https://arxiv.org/abs/1509.06059}{arXiv:1509.06059}, \S4 and Appendix C.
\bibitem{dww} L. Duan, X. Wang and A. Weiss, \emph{Five-dimensional compatible systems and the Tate conjecture for elliptic surfaces}, \href{https://arxiv.org/abs/2406.03617}{arXiv:2406.03617}.
\bibitem{klv} D. Kazhdan, M. Larsen and Y. Varshavsky, \emph{The Tannakian formalism and the Langlands conjectures}, \href{https://arxiv.org/abs/1006.3864}{arXiv:1006.3864}.
\bibitem{long} C. D. Long, \emph{Connected monodromy without a common rational representation}, \href{https://hexagonmath.org/2612.13014v1}{Hexagon 2612.13014v1}.
\bibitem{pat2} S. Patrikis, \emph{Generalized Kuga--Satake theory and good reduction properties of Galois representations}, \href{https://arxiv.org/abs/1604.05821}{arXiv:1604.05821}.
\bibitem{pat1} S. Patrikis, \emph{Variations on a theorem of Tate}, \href{https://arxiv.org/abs/1207.6724}{arXiv:1207.6724}.
\end{thebibliography}
\end{document}